\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\R}{\mathbb R}
\newcommand{\dd}{\mathrm d}
\newcommand{\A}{\mathcal A}
\newcommand{\Hh}{\mathcal H}
\newcommand{\calD}{\mathcal D}
\allowdisplaybreaks
\title{The sharp one-sided logarithmic threshold for local energy regularity in vacuum quantum field theory}
\author{Lin Tao\\Independent Researcher, Shanghai, China\\ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}}
\date{25 December 2026\quad Public research draft (Rev. 1)}
\begin{document}
\maketitle
\begin{abstract}
We determine the exact integrability boundary for high-energy regularity of strictly local bounded operators in a relativistic vacuum net. For a nonnegative nondecreasing energy weight $\theta$, divergence of $\int_1^\infty\theta(E)E^{-2}\dd E$ forces any bounded local $A$ with $e^{\theta(H)}A\Omega$ finite to be scalar. Only the energy distribution of $A\Omega$ is constrained; no restriction on $A^*\Omega$ is needed. The proof applies the classical one-sided Levinson gap theorem to the signed commutator spectral measure after compact spectral convolution. For finite logarithmic integral we construct compact-time probability smoothings with arbitrarily small localization overhead that realize the prescribed decay, giving a strong-* approximation of every bounded operator in a smaller double cone. For subadditive weights on this side of the threshold these approximants preserve the weighted energy domain as bounded maps in both adjoint directions. In particular $E/\log^p(e+E)$ has exact boundary $p=1$, not the exponential scale alone. We further show that phase-space compactness of the damped local map, in a properly infinite local algebra, is compatible with norm-one high-energy tail maps and a residual set of arbitrarily slow individual tails along subsequences. We separate this result from the nuclearity bound and from the norm of an energy-domain-preserving local operator. No mass gap or free-field form-factor formula is needed for the threshold.
\end{abstract}

\section{Question and relation to existing results}
Consider a strictly localized bounded operator applied to the vacuum. The usual spectrum condition permits analytic continuation of positive-energy matrix elements, while locality forces commutators to vanish near spacelike separation. The associated Reeh--Schlieder property is a foundational feature of relativistic quantum fields \cite{Haag}. What is the exact rate at which the high-energy portion of a non-vacuum local excitation can disappear? This question concerns one vector and one bounded local operator, whereas Buchholz--Wichmann nuclearity bounds a damped map on the whole local algebra \cite{BW}. Neither notion is a pointwise substitute for the other.

The analytic-time and two-sided Denjoy--Carleman arguments often used in this problem leave a particular gap: a non-self-adjoint operator may have an extremely regular vector $A\Omega$ and no specified regularity of $A^*\Omega$. The logarithmic boundary is then not decided by an estimate of derivatives of both terms in the commutator. We use the classical \emph{one-sided} Levinson gap theorem \cite[Theorem XXII, p.~74]{Levinson}, rather than claim a new harmonic-analysis uniqueness theorem. The present contribution is its precise implication for bounded local vacuum excitations (including arbitrary spectral type), a matching locality-preserving construction for every integrable monotone weight, and the connection with operator domain regularity and phase-space compactness. Our treatment does not assert absolute priority over every application of quasi-analyticity in algebraic QFT.

\section{Setting and sharp threshold}
Let $\A(\mathcal O)$ be an isotonic local net of von Neumann algebras on $\Hh$, with strongly continuous time translations $U(t)=e^{itH}$, $H\ge0$, invariant unit vacuum $\Omega$ with $\ker H=\mathbb C\Omega$, and time covariance. Assume the vacuum is cyclic for any nonempty double cone and separating for bounded double cones with a nonempty spacelike complement. For concentric double cones $\mathcal O_r\subset\mathcal O_R$ use the geometric property $\alpha_t(\A(\mathcal O_r))\subset\A(\mathcal O_R)$ for $|t|<R-r$, where $\alpha_t(A)=U(t)AU(t)^*$. Every bounded double cone has a nonempty fixed spacelike double cone that stays spacelike for a small open interval of time translates. These are the only geometric and vacuum assumptions used in the main result. The net is nontrivial, so $\A(\mathcal O)\Omega$ contains non-vacuum vectors in every nonempty double cone. Write $P$ for the spectral measure of $H$ and $Q_E=P((E,\infty))$. Let $\theta:[0,\infty)\to[0,\infty)$ be finite, locally bounded, nondecreasing and Borel measurable. Energy is in fixed units. Changing the weight by a finite constant or modifying it on bounded intervals does not affect the question.

\begin{theorem}[Exact logarithmic boundary]
\label{main}
\begin{enumerate}
\item If
\begin{equation}
 I_\theta=\int_1^\infty \frac{\theta(E)}{E^2}\dd E=\infty,
 \label{int}
\end{equation}
then a bounded $A\in\A(\mathcal O_R)$ satisfying $\|Q_E A\Omega\|\le C e^{-\theta(E)}$ for all sufficiently large $E$ must be scalar. In particular the same conclusion holds if $A\Omega\in\calD(e^{\theta(H)})$. There is no hypothesis on $A^*\Omega$.
\item If $I_\theta<\infty$, for every $r<R$ and every bounded $A_0\in\A(\mathcal O_r)$ there are operators $A_\epsilon\in\A(\mathcal O_R)$, $\|A_\epsilon\|\le\|A_0\|$, converging strongly-* to $A_0$ as $\epsilon\downarrow0$, such that
\begin{equation}
 A_\epsilon\Omega,\ A_\epsilon^*\Omega\in\calD(e^{\theta(H)}).
 \label{twodomain}
\end{equation}
They can be chosen self-adjoint when $A_0$ is self-adjoint. In particular nontrivial bounded self-adjoint operators with this energy regularity exist in every nonempty double cone. The weighted norm bound may depend on $\epsilon$ and no uniform bound as $\epsilon\to0$ is claimed.
\end{enumerate}
\end{theorem}

\subsection{Necessity: a one-sided commutator gap}
We use the classical Levinson assertion for an integrable complex function $g$ on the line: if $|g(u)|\le C e^{-\vartheta(u)}$ as $u\to+\infty$, with $\vartheta$ nonnegative increasing and $\int_1^\infty\vartheta(u)u^{-2}\dd u=\infty$, its Fourier transform cannot be zero on a nonempty open interval unless $g=0$ \cite{Levinson}. This is a one-sided condition; there is no assumed decay on the other half-line beyond integrability. The statement is about $L^1$ functions, so it cannot be applied directly to a possibly singular field spectral measure without a further step.

Fix a nonempty double cone $D$ spacelike to $\mathcal O_R$ and all its sufficiently small time translates. For bounded $B\in\A(D)$, with the scalar product linear in its second argument, define
\[
 F_1(t)=\langle B^*\Omega,e^{itH}A\Omega\rangle,qquad
 F_2(t)=\langle A^*\Omega,e^{-itH}B\Omega\rangle .
\]
By locality their difference vanishes for $|t|<t_0$ with $t_0>0$. Indeed these are respectively the vacuum expectations of $B\alpha_t(A)$ and $\alpha_t(A)B$. Define a finite complex measure $\nu_B$ on $\R$ by taking the spectral matrix measure of $F_1$ on $[0,\infty)$ minus the reflected spectral matrix measure of $F_2$ on $(-\infty,0]$, including the two contributions at zero. Thus
\[
 F_1(t)-F_2(t)=\int e^{itu}\dd\nu_B(u).
\]
For a Borel subset $S$ of $(E,\infty)$,
\begin{equation}
 |\nu_B|(S)\le\|B^*\Omega\|\,\|P(S)A\Omega\|.
 \label{variation}
\end{equation}
To verify this for total variation, sum the absolute values over any finite measurable partition of $S$, apply Cauchy--Schwarz for the two orthogonal spectral families, and take the supremum over partitions. This argument also shows finiteness of the measures on both halves of the line. It needs no estimate of the negative half-line distribution beyond finite total variation.

Choose a nonzero $k\in C_c^\infty((-1,1))$, and convolve in the \emph{energy} variable: $g(u)=\int k(u-v)\dd\nu_B(v)$. Then $g\in L^1(\R)$, with Fourier transform $\widehat k(t)(F_1(t)-F_2(t))$ zero on $(-t_0,t_0)$. For $u>2$,
\[
 |g(u)|\le\|k\|_\infty |\nu_B|((u-1,\infty))
          \le C\|k\|_\infty\|B^*\Omega\|e^{-\theta(u-1)} .
\]
The shifted weight still has divergent integral: substitute $v=u-1$ and compare $(v+1)^{-2}$ with $v^{-2}$ for $v\ge1$. Levinson's theorem gives $g=0$. Since $\widehat k$ is a nonzero entire function, its real zeros are discrete. By continuity the Fourier--Stieltjes transform of $\nu_B$ is therefore zero everywhere; uniqueness for finite complex measures gives $\nu_B=0$. Equivalently one may use a sequence of compact approximate identities. We emphasize that the spectral convolution has retained the time gap by multiplication, not by smoothing time in a manner that could fill the gap.

The two spectral measures of $F_1$ and $F_2$ are now equal, so their support is contained in their intersection $\{0\}$. In particular
\[
 \langle B^*\Omega,(1-P(\{0\}))A\Omega\rangle=0
 \qquad(B\in\A(D)).
\]
Cyclicity gives $(1-P(\{0\}))A\Omega=0$. Vacuum uniqueness and separating property for $\A(\mathcal O_R)$ imply
$A=\langle\Omega,A\Omega\rangle I$. The weighted-domain implication follows from
$\|Q_E A\Omega\|\le e^{-\theta(E)}\|e^{\theta(H)}A\Omega\|$.
All steps used only the one-sided tail of $A\Omega$. This proves part 1 of Theorem \ref{main}.

\subsection{Sufficiency: explicit compact probability kernels}
The matching construction uses a classical non-quasianalytic infinite-convolution idea (compare Ingham \cite{Ingham}). We give it directly for every nondecreasing integrable weight, without assuming any differentiability or asymptotic shape.

\begin{lemma}[Small-support probability smoothing]
\label{kernel}
For any nonnegative nondecreasing $\Psi$ with $I_\Psi<\infty$ and any $\delta>0$, there exists an even nonnegative $f\in C_c^\infty((-\delta,\delta))$ with unit integral and
\[
 |\widehat f(u)|\le C_{\Psi,\delta}e^{-\Psi(|u|)-\sqrt{|u|}}.
\]
\end{lemma}
\begin{proof}
Use $W(x)=\Psi(x)+\sqrt{x}$, with finite logarithmic integral. For integers $j\ge J$, put
\[
 b_j=2^{1-j},\qquad m_j=\max\bigl(1,\lceil W(2^{j+1})/\log 2\rceil\bigr).
\]
Take $m_j$ copies of the symmetric uniform probability on $[-b_j,b_j]$ for each $j$, and convolve all of them. The sum of the support radii is finite and its tail can be arbitrarily small, since
\[
 \sum_{j\ge J}2^{-j}W(2^{j+1})<\infty
\]
by monotonicity and the integrals over $[2^{j+1},2^{j+2}]$. Choose $J$ so that $\sum m_j b_j<\delta$. The independent bounded random variables therefore have a convergent sum supported in this interval (or use weak convergence of probability measures). Their characteristic functions are sinc factors. For $2^j\le|u|<2^{j+1}$, each factor for block $j$ has absolute value at most $1/2$ because $b_j|u|\ge2$. All other factors have modulus at most one. The infinite product is bounded by $2^{-m_j}\le e^{-W(2^{j+1})}\le e^{-W(|u|)}$. The bounded-frequency range is absorbed into a finite prefactor. Rapid decay implies that the measure has a smooth density by Fourier inversion and integrability of every frequency power. Its nonnegativity, symmetry, support and mass one follow from the probability construction. This proves the lemma.
\end{proof}

For $\epsilon<R-r$, let $f_\epsilon$ be a kernel of Lemma \ref{kernel} with $\delta=\epsilon$ and $\Psi=\theta$. Define the weak (equivalently strong, vector by vector) integral
\[
 A_\epsilon=\int f_\epsilon(t)\alpha_t(A_0)\dd t .
\]
Every integrand is in $\A(\mathcal O_R)$ and the local von Neumann algebra is weakly closed. The probability kernel gives the norm bound, self-adjointness for self-adjoint input and strong-* convergence as the time support shrinks, by strong continuity of $U(t)$ and uniform boundedness on this support. Vacuum invariance gives $A_\epsilon\Omega=\widehat f_\epsilon(H)A_0\Omega$ with $\widehat f(u)=\int f(t)e^{itu}\dd t$. The same multiplier applies to $A_0^*$ because $f$ is real. Its weighted supremum is finite, giving (\ref{twodomain}) and the stated tail rate. For nontrivial self-adjoint $A_0$ in a smaller double cone, separation and strong convergence imply that for small enough $\epsilon$ the vector $A_\epsilon\Omega$ has a nonzero non-vacuum component. Cyclicity provides such a choice in every nonempty double cone. The proof does not require an energy distribution absolutely continuous with respect to Lebesgue measure.

For any fixed $r<R$, the vacuum vectors of the approximants are dense in $\Hh$ by cyclicity of the smaller cone. In a net with inner continuity (the algebra of the larger cone is generated by the smaller ones), these regular bounded operators are also strong-* dense in the larger algebra, with the usual bounded approximation on its unit ball obtained from Kaplansky density. We do not assume inner continuity to conclude the narrower statement of Theorem \ref{main}.

\section{A stronger weighted energy-domain statement}
The vector regularity above is not, in general, the assertion that $A$ maps a whole weighted energy domain continuously into itself. The following additional result handles that distinction without treating a scalar Fourier multiplier as a norm bound on an arbitrary Schur multiplication between spectral subspaces.

\begin{theorem}[Strong-* approximation by weighted-domain-preserving operators]
\label{weighted}
Assume $I_\theta<\infty$ and that the nondecreasing weight is subadditive, $\theta(x+y)\le\theta(x)+\theta(y)$ for $x,y\ge0$. In Theorem \ref{main}, part 2, the approximants can be chosen such that both maps
\[
 e^{\theta(H)} A_\epsilon e^{-\theta(H)},\qquad
 e^{\theta(H)} A_\epsilon^* e^{-\theta(H)}
\]
are everywhere defined and bounded. Conversely, for a divergent monotone weight, boundedness and domain invariance in even the first direction for a bounded strictly local operator imply it is scalar.
\end{theorem}

\begin{proof}
For any small $\epsilon>0$, take an even probability kernel $g$ of support radius $<\epsilon/3$ from Lemma \ref{kernel}, with $\Psi(u)=2\theta(2u)$. The integral condition is preserved by this rescaling. Set $f=g*g*g$, still a nonnegative even probability kernel supported in $(-\epsilon,\epsilon)$. Its Fourier transform and its first two derivatives obey
\begin{equation}
 |\partial_u^j\widehat f(u)|\le C e^{-2\theta(2|u|)-\sqrt{|u|}},\quad j=0,1,2 .
 \label{diffkern}
\end{equation}
Indeed $\widehat f=\widehat g^3$: in each term of these derivatives at least one factor is undifferentiated, and the differentiated factors are uniformly bounded by the first two moments of the compact probability measure. The same strong-* approximation and norm bounds already proved apply to the new $f$.

Use a smooth partition of unity $\chi_n(u)=\chi(u-n)$, $n\in\mathbb Z$, supported on $[n-1,n+1]$, with uniformly bounded derivatives (take a nonnegative smooth bump whose integer translates cover the line, divided by their positive periodic sum). Define $k_n$ by $\widehat k_n=\chi_n\widehat f$, and
$A_n=\int k_n(t)\alpha_t(A_0)\dd t$. By inverse Fourier integration and two integrations by parts,
\[
 \|k_n\|_1\le C_\chi\sup_{|u-n|\le1}\sum_{j=0}^2|\partial_u^j\widehat f(u)|.
\]
Here split $|t|\le1$ and $|t|>1$, bounding the latter using an integrable $t^{-2}$ envelope. By (\ref{diffkern}) the sum of these bounds is finite, so $\sum k_n=f$ in $L^1$ by uniqueness of Fourier transform, and $\sum A_n=A_\epsilon$ in operator norm.

Let $P_j=P([j,j+1))$ for integer $j\ge0$. We have $P_j A_n P_k=0$ when $|j-k-n|>2$. To verify this without a Schur norm claim, first replace the bounded restricted Hamiltonians on $P_j\Hh$ and $P_k\Hh$ by their step spectral approximations; each term in the integral has energy difference in the two unit intervals, where $\widehat k_n=0$ under the stated strict separation. Uniform spectral approximation and dominated convergence for $k_n\in L^1$ give the assertion for the actual bounded restrictions. There is no bound on a general scalar multiplier on allowed blocks; their operator norms are simply at most $\|A_n\|\le\|k_n\|_1\|A_0\|$.

For fixed $n$, on the finite-energy core the conjugated block
$P_j e^{\theta(H)}A_n e^{-\theta(H)}P_k$ has norm at most
$e^{\theta(j+1)-\theta(k)}\|A_n\|$.
On allowed diagonals this factor is at most $e^{\theta(|n|+3)}$ by monotonicity and subadditivity (if $j+1<k$, the factor is at most one). Each fixed diagonal of blocks defines a bounded operator with norm at most the supremum of its block norms, since its input and output spaces are each orthogonal. There are at most five diagonals. Thus $B_n=e^{\theta(H)}A_n e^{-\theta(H)}$ extends boundedly with
\[
 \|B_n\|\le5e^{\theta(|n|+3)}\|k_n\|_1\|A_0\|.
\]
The identity on all input vectors follows from the closedness of $e^{\theta(H)}$ and finite-energy approximation, not just a formal conjugation of unbounded operators. For sufficiently large $|n|$ the argument $2(|n|-1)$ is at least $|n|+3$. Equations (\ref{diffkern}) and the bound on $k_n$ imply $\sum \|B_n\|<\infty$, since the remaining stretched-exponential factor is summable. Apply closedness once more to the norm-convergent partial sums of $A_n$ and $B_n$, evaluated on $e^{-\theta(H)}\xi$ and $\xi$, respectively. This proves the bounded weighted conjugation as claimed. Repeat the reasoning for $A_0^*$; the real kernel guarantees the adjoint is the corresponding approximation. Conversely, $\Omega$ belongs to the weighted domain, and domain invariance of $A$ gives $A\Omega\in\calD(e^{\theta(H)})$; Theorem \ref{main} then forces scalarity.
\end{proof}

\begin{corollary}[Logarithmic borderline, including one-sided non-self-adjoint operators]
For any $c>0$ and $p>0$, take the asymptotic weight
$\theta(E)=c E/\log^p(e+E)$. Then for $p\le1$ no non-scalar bounded local operator can have
$\|Q_E A\Omega\|=O(e^{-c E/\log^p(e+E)})$, even with no information on the adjoint. For $p>1$ nontrivial bounded local self-adjoint operators with the stipulated decay exist in every double cone; they can additionally preserve the corresponding weighted energy domain. The same dichotomy applies to iterated logarithms according to (\ref{int}).
\end{corollary}
The integral is decided by comparison with $\int^\infty \dd E/(E\log^p E)$. The function is increasing eventually; one may replace its low-energy portion by a nondecreasing linear extension from a sufficiently large point to the origin. The ratio to $E$ is nonincreasing after this modification, which implies subadditivity by writing $\theta(x+y)=(x+y)\theta(x+y)/(x+y)$ and comparing separately with $\theta(x)$ and $\theta(y)$. Bounded changes of the weight do not affect the domains or rates.

\section{Nuclearity does not force uniform or generic individual tails}
We now give an independent distinction on the same fixed local algebra. Suppose $\mathcal M=\A(\mathcal O_R)$ is properly infinite, and the phase-space map $T_\beta:A\mapsto e^{-\beta H}A\Omega$ is compact (in particular nuclear) for at least one $\beta>0$. Proper infiniteness provides a sequence of isometries $V_j\in\mathcal M$ with $V_i^* V_j=\delta_{ij}I$. These assumptions are explicit and not needed above. They hold in usual type-III examples with phase-space nuclearity; we do not derive them from locality alone.

\begin{theorem}[Maximal tail maps and residual slowness]
\label{nuclear}
For every finite energy $E$,
\[
 \|A\mapsto Q_E A\Omega\|_{\mathcal M\to\Hh}=1.
\]
For every positive function $\eta(E)\to0$ there exists a norm-one self-adjoint local operator $A$ for which
$\limsup_{E\to\infty}\|Q_E A\Omega\|/\eta(E)=\infty$.
More precisely, in the real Banach space of self-adjoint elements a residual (dense $G_\delta$) set has this property along any fixed sequence $E_j\to\infty$ with $\eta(E_j)>0$.
\end{theorem}
\begin{proof}
The vectors $V_j\Omega$ are orthonormal, hence converge weakly to zero. The low-energy map $P([0,E])A\Omega=P([0,E])e^{\beta H}T_\beta(A)$ is compact, because the prefactor is bounded. Thus the low-energy projections of the orthonormal vectors form a relatively compact sequence which converges weakly to zero and hence in norm to zero. Their high-energy norms tend to one. The tail map norm is at most one, so equality follows. Splitting an isometry into its self-adjoint real and imaginary parts (each norm at most one) shows that the norm of the tail map restricted to the self-adjoint space is at least $1/2$ for all $E$.

The real-linear continuous maps $L_j(A)=Q_{E_j}A\Omega/\eta(E_j)$ thus have unbounded norms. For each positive integer $m$, the open set $\bigcup_j\{A:\|L_j(A)\|>m\}$ is dense: if a nonempty ball missed it, linearity and differences inside that ball would bound all the map norms uniformly, a contradiction. The Baire category theorem gives a dense $G_\delta$ of self-adjoint elements with unbounded ratios. Each finite set of $j$ contributes a finite maximum, so the limsup is infinite. Rescaling any such nonzero element gives the claimed norm-one example. This is a subsequence statement; no prescribed pointwise lower bound at all large energies is asserted.
\end{proof}

This result is not in conflict with strong-* approximation by regular observables: the norm topology governing the residual set is different, and the weighted bounds of the compact-time approximants need not be uniform. Nor is exponential damping useless. For example, if $\|T_\beta\|_1\le\exp[c_0(R/\beta)^n]$ for $0<\beta\le\beta_0$, nuclear ideal composition yields
\[
 \|A\mapsto P([0,E])A\Omega\|_1
 \le\inf_{0<\beta\le\beta_0}\exp(\beta E+c_0(R/\beta)^n).
\]
The stationary minimum for $\beta_*=(n c_0 R^n/E)^{1/(n+1)}\le\beta_0$ has logarithm
\[(n+1)c_0^{1/(n+1)}n^{-n/(n+1)}(RE)^{n/(n+1)};\]
otherwise use $\beta_0$. This is a collective low-energy map estimate, not an upper envelope on individual undamped high-energy tails. Theorem \ref{nuclear} demonstrates the distinction exactly rather than postulating an arbitrarily slowly convergent series of Weyl operators whose contributions might cancel.

\section{A caution about state-energy truncation}
A separate bound sometimes conflated with local operator regularity concerns a normalized vector $\psi$ with $\|(H+\mu)^k\psi\|\le(E+\mu)^k$, $\mu,k>0$. For cutoff $E'>E$ let $p=\|Q_{E'}\psi\|^2$. Spectral Markov bounds sharpen to
\[
 p\le q:=\frac{(E+\mu)^{2k}-\mu^{2k}}{(E'+\mu)^{2k}-\mu^{2k}}<1.
\]
For any bounded $A$, the error from using the unnormalized projected vector $\psi_<=(1-Q_{E'})\psi$ is controlled by the exact global trace norm
\[
 \bigl\||\psi\rangle\langle\psi|-|\psi_<\rangle\langle\psi_<|\bigr\|_1
 =\sqrt{p(4-3p)}.
\]
Indeed the difference has the two-by-two matrix
$\left(\begin{smallmatrix}0&\sqrt{p(1-p)}\\\sqrt{p(1-p)}&p\end{smallmatrix}\right)$
in the normalized lower/upper components. The correct envelope knowing only $p\le q$ is $\sqrt{q(4-3q)}$ for $q\le2/3$, and $2/\sqrt3$ otherwise. The expression itself decreases for $p>2/3$, so substituting an arbitrary upper bound for $p$ directly into this expression is invalid. The exact trace-norm duality saturates over the full $\mathcal B(\Hh)$, not necessarily over a fixed local algebra. This correction does not prove a local sharp truncation constant or a finite-energy local implementation.

\section{Conclusion}
The logarithmic integral, not just the Gevrey index or the exponential boundary, determines whether a strictly localized bounded nontrivial operator can have a prescribed weighted vacuum vector. The obstruction works for a single non-self-adjoint vector without any adjoint regularity. On the integrable side, arbitrarily small localization overhead suffices for actual norm-bounded local smoothings, including weighted-domain-preserving operators for subadditive weights. Phase-space compactness by itself says something different: it controls families after damping and is consistent with maximal undamped tail maps and arbitrarily slow individual vectors. These are statements about fixed local algebras and energy spectral measures; they require neither a free-field truncation nor a numerical form-factor estimate. No quantitative remote preparation cost or generic pointwise lower envelope for every energy is inferred.

\paragraph{Data availability.} No new empirical data are used. The manuscript source and illustrative diagnostic code accompany the paper.
\paragraph{AI disclosure.} This work was developed under the author's direction with extensive assistance from generative AI in mathematical research and manuscript preparation. The AI assistant contributed to the mathematical arguments and drafted most of the manuscript.

\end{document}